\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\n}[1]{\|#1\|}

\newcommand{\mm}{\mathbf m}
\newcommand{\cL}{\mathcal L}
\newcommand{\cM}{\mathcal M}
\newcommand{\cN}{\mathcal N}
\newcommand{\cC}{\mathcal C}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\Rea}{Re}
\title[Prescribed derivatives of the rotation number]{Prescribing derivatives of the rotation number of Hill's equation at high frequency}
\author{Zhisong He}
\address{Independent researcher. ORCID: 0009-0000-2225-2186}
\date{31 December 2026}
\begin{document}
\begin{abstract}
Let $\nu(\rho)$ be the rotation number of $y''+(\rho^2+V)y=0$ with a $\pi$-periodic real potential $V$. At a high frequency $p$ we prescribe the value $\nu(p)=p+D$ exactly, together with the first $m$ derivatives of $\nu$ on their natural scale $1/p$, and ask whether a potential with these data exists. To leading order this is a truncated moment problem on the set $\{1/(\beta-n):n\in\Z\}\cup\{0\}$, where $\beta\equiv p+D$ modulo $1$. Data in the interior of the moment cone can be realized and data outside cannot. The subject of this paper is the boundary of the cone, where the answer depends on all orders in $1/p$. For $m\le4$ and every boundary point whose representing measure does not charge the accumulation point $0$, we prove an alternative: either the data are realized exactly, by positive real-analytic potentials, at all large frequencies, or every potential misses them by at least $cp^{-L}$, with $L$ bounded by a universal constant. For data generated by $s$ nodes we show that $2s+2$ is the largest number of derivatives that can ever be matched exactly, and we determine the optimal error in the next derivative by a dual problem for polynomials that are nonnegative on a discrete set. The proofs compare an arbitrary potential with a finite-gap potential that has the same Fourier coefficients at the relevant frequencies in a phase coordinate. The comparison family is analytic in $1/p$ up to $1/p=0$.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{The question}
Let $V$ be a real continuous $\pi$-periodic function and let $\nu(\rho)=\nu(\rho;V)$ be the rotation number of
\begin{equation}\label{hill}
y''+(\rho^2+V(x))y=0,
\end{equation}
that is, the mean angular velocity of $(y,y')$, normalized so that $\nu(\rho;0)=\rho$. At points where $\nu\notin\Z$ equation \eqref{hill} is elliptic and $\nu$ is real-analytic in $\rho$. All derivatives of $\nu$ are taken with $V$ fixed. We ask which values of $\nu$ and of finitely many of its derivatives can occur at one high frequency.

Fix $\alpha\in\R$ and $D>0$ such that $\beta:=\alpha+D\notin\Z$, and for integers $N\to\infty$ set
\[
p=N+\alpha,\qquad K=p+D=N+\beta,\qquad e=1/p .
\]
We always require $\nu(p)=K$ exactly. A potential with this property is called \emph{matched}. The natural size of $V$ is then $p$. For matched $V$ and $m\ge1$ define $b_p(V)=(b_{p,k})_{0\le k<m}$ by
\begin{equation}\label{b}
b_{p,k}=2(-1)^k[t^k]\Big(\frac{\nu(p+t)-K-t}{et}+D\Big),
\end{equation}
where $[t^k]$ denotes a Taylor coefficient at $t=0$. Thus $b_{p,0}=2p(\nu'(p)-1)+2D$ and $b_{p,k}=2(-1)^kp\,\nu^{(k+1)}(p)/(k+1)!$ for $k\ge1$, so $b_p$ lists the derivatives $\nu',\dots,\nu^{(m)}$ on the scale $1/p$. Given $b\in\R^m$, we want to know whether $b_p(V)=b$ has a solution for large $N$ and, if not, how small $|b_p(V)-b|$ can be. For $m=2$ and $b=(2D,0)$ these are the conditions $\nu'(p)=1$, $\nu''(p)=0$, whose cost in terms of the total variation of $V$ was studied in \cite{HeF}.

\subsection{The leading order}
Put
\[
d_n=\beta-n,\quad X_n=\frac1{d_n}\ (n\in\Z),\qquad \mathcal S=\{X_n:n\in\Z\}\cup\{0\},\qquad \mm(X)=(1,X,\dots,X^{m-1}) .
\]
The set $\mathcal S$ is compact, and $0$ is its only accumulation point, from both sides. Let
\[
\cM=\Big\{\int_{\mathcal S}\mm\,d\lambda:\ \lambda\ge0\text{ a finite measure on }\mathcal S\Big\}\subset\R^m .
\]
This is a closed convex cone with nonempty interior. We shall see (Section~\ref{sec:unif}) that for matched potentials with bounded $b_p$
\[
b_p(V)=\frac4e\sum_{l>0}|h_l|^2\mm(X_{l-N})+O(\sqrt e),
\]
where $h_l$ are Fourier coefficients of a certain function attached to $V$. Therefore every limit of the vectors $b_p$ lies in $\cM$. If $b\notin\cM$, then $|b_p(V)-b|\ge c>0$ for all matched potentials and all large $N$. If $b$ is an interior point of $\cM$, a perturbation argument gives exact solutions. On the boundary the representing measure is unique, and the higher order terms decide.

\subsection{Results}
In all statements, ``for all large $N$'' refers to a threshold that may depend on $\alpha,D,b$. Lower bounds hold for \emph{all} matched real continuous potentials, without any assumption on their sign, size or regularity. The solutions that we construct are real-analytic and strictly positive, and satisfy $V=2pD+O(\sqrt p)$ and $\int_0^\pi|V'|\,dx=O(p^{3/2})$. We call such solutions \emph{regular}.

\begin{theorem}\label{dich}
Let $m\le4$ and let $b\in\R^m$. If $b\in\partial\cM$, assume that its (unique) representing measure does not charge the point $0$. Then exactly one of the following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For all large $N$ there is a regular matched potential with $b_p(V)=b$.
\item There are $c>0$ and an integer $L\ge0$ such that $|b_p(V)-b|\ge c\,p^{-L}$ for all large $N$ and all matched potentials $V$.
\end{enumerate}
In case \textup{(b)} one can take $L\le L_*$, where $L_*$ is a universal constant that does not depend on $\alpha,D,b$.
\end{theorem}

So arbitrarily good approximation, in the sense of an error $o(p^{-L})$ for every $L$, implies exact solvability. We do not know an explicit value for $L_*$. For general $m$ the proof yields a step-by-step procedure (Proposition~\ref{step}), which decides the question as long as the measures that occur do not charge $0$. For $m\le4$ this can be guaranteed.

The next two results concern data generated by finitely many nodes. Let $I\subset\Z$ be a set of $s\ge1$ indices, $q_i>0$ for $i\in I$, and
\begin{equation}\label{target}
b=4\sum_{i\in I}q_i\mm(X_i).
\end{equation}
If $m\ge2s+1$, the polynomial $\prod_{i\in I}(X-X_i)^2$ shows that $b\in\partial\cM$ and that \eqref{target} is its unique representation.

\begin{theorem}\label{count}
Let $\alpha\in\R$, $D>0$, $\beta\notin\Z$ and $s\ge1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $m\ge2s+3$, no $b$ of the form \eqref{target} is attained for large $N$. More precisely $|b_p(V)-b|\ge c/p$ for all large $N$ and all matched $V$.
\item If $m=2s+2$, there are a set $I$ with $s$ elements and $\delta>0$ such that for all choices $0<q_i<\delta$ the vector \eqref{target} is attained by regular potentials for all large $N$.
\end{enumerate}
\end{theorem}

Now let $m=2s+2$ and suppose that the $m$ prescribed quantities are matched exactly. By (i) the next one, $b_{p,m}$, cannot equal $b_m:=4\sum_iq_iX_i^m$. We determine the smallest possible error. Write $Q(X)=\prod_{i\in I}(X-X_i)$. For polynomials $T$ of degree at most $m$ that are divisible by $Q$ let
\begin{equation}\label{L}
\begin{aligned}
\cL(T)&=2\Big(D^2-2\sum_{i\in I}d_iq_i\Big)T(0)-2D\,T'(0)\\
&\quad+2\sum_{i\in I}\Big[(B_i+4q_i^2)X_iT'(X_i)+q_i^2X_i^2T''(X_i)\Big],\\
B_i&=-2q_i(D+q_i)+4q_i\sum_{j\in I,\,j\ne i}\frac{q_jd_j}{d_j-d_i}.
\end{aligned}
\end{equation}
Let $\mathcal S_I=\mathcal S\setminus\{X_i:i\in I\}$ and let $\cD$ be the set of monic polynomials of degree $m$ that are divisible by $Q$ and nonnegative on $\mathcal S$.

\begin{theorem}\label{opt}
Let $m=2s+2$ and let $b$ be given by \eqref{target}. Suppose that for infinitely many $N$ there are matched potentials with $b_p(V)=b$. Then
\begin{equation}\label{M}
M:=\max_{T\in\cD}\cL(T)
\end{equation}
is finite and attained, and along any sequence of such potentials
\[
\liminf_{N\to\infty}\,p\,(b_{p,m}(V)-b_m)\ge M\ \ge\ 4\sum_{i\in I}q_i^2X_i^4Q'(X_i)^2>0 .
\]
The value $M$ is attained as a limit by some sequence of exact solutions of $b_p(V)=b$. The maximum in \eqref{M} is attained by a polynomial of the form
\begin{equation}\label{pairs}
T(X)=X^{2h}\prod_{j=1}^{s+1-h}(X-a_j)(X-a_j'),\qquad h\ge0,
\end{equation}
where the $a_j,a_j'$ are distinct points of $\mathcal S\setminus\{0\}$, each pair $a_j,a_j'$ consists of neighbours in $\mathcal S$ on the same side of $0$, and all $X_i$, $i\in I$, occur among them.
\end{theorem}

The formula \eqref{L} contains no phases, although the potentials that generate a given $b$ to leading order depend on $s$ free phases. In our approach this is automatic, since the spectral data of the comparison family do not depend on phases.

Finally we carry out the procedure behind Theorem~\ref{dich} in a one-parameter family where it needs three steps. It shows that membership in the closed cone at the first correction does not decide the question.

\begin{theorem}\label{example}
Let $m=4$, $\beta=\frac12$, $I=\{4\}$, so that $d_4=-\frac72$. For $r\in[2,10]$ put
\[
f=49r^2+32r+44,\qquad q=\frac{49(11r-14)}{2f},\qquad D=rq,\qquad b_k=4q\,(-\tfrac27)^k .
\]
The polynomial
\[
G(r)=83006r^5-125391r^4-2880490r^3+11192222r^2-14556608r+6764296
\]
has exactly two zeros in $[2,10]$, $r_-=2.0147466\ldots$ and $r_+=4.2443215\ldots$. For $r\in[2,r_-]\cup[r_+,10]$ the vector $b$ is attained by regular potentials for all large $N$. For $r\in(r_-,r_+)$ every matched potential satisfies $|b_p(V)-b|\ge c\,p^{-2}$ for large $N$, and this power cannot be improved.
\end{theorem}

\subsection{Idea of the proof}
Let $\psi$ be the complex Bloch solution of \eqref{hill} at $\rho=p$. We use its phase, divided by $K$, as a new variable $u$ and write $dx/du=1+h(u)$. Then $h$ has mean zero, and \eqref{hill} becomes
\begin{equation}\label{Zeq}
Z''+\big[K^2+(2pt+t^2)(1+h)^2\big]Z=0,\qquad\rho=p+t .
\end{equation}
The potential has disappeared, the condition $\nu(p)=K$ is built in, and $b_p$ is a function $b(h)$. It is quadratic to leading order, with weights that are large only for the frequencies $l=N+n$ with bounded $n$.

The main difficulty is that errors have to be controlled to arbitrarily high order in $e$, for potentials about which nothing is known. Perturbation series in $h$ do not do this. We proceed as follows. For a finite set $J\subset\Z$ we construct a family of finite-gap potentials whose gaps are opened only at the frequencies $N+j$, $j\in J$. After the periods of the underlying differential have been regularized, the family is analytic in $e$ near $e=0$, and its data are given by a function $B_J(e,w)$ of the weights $w=(w_j)_{j\in J}$ alone. Given an arbitrary matched potential, we choose the member of the family for which $h$ has the same Fourier coefficients at $N+j$, $j\in J$. Two facts make the comparison exact enough. First, the derivative of $b$ at a finite-gap point has a small range: the gradients of all $\nu(\rho)$ are multiples of values of one polynomial of degree $|J|$ in the spectral parameter, so they span a space of dimension at most $|J|+1$. Therefore the first variation of $b$ in \emph{all} directions is contained in the range of $D_wB_J$. Secondly, the second variation is positive on the remaining frequencies when tested against suitable polynomials. This gives an identity (Lemma~\ref{comp}) in which the unknown part of the potential enters only through a nonnegative sum. The proof of Theorem~\ref{dich} is then a descent: the first nonvanishing Taylor coefficient of $b-B_J(e,w)$ is tested against a moment cone. If it is outside, we get a lower bound, and if it is inside, exact solutions. If it is on the boundary, we enlarge $J$, and the codimension drops.

\subsection{Relation to known work}
The quasimomentum of a \emph{given} Hill operator and its inverse theory are classical, see \cite{MO,MT,GT}, and the finite-gap potentials that we use go back to the work described in \cite{Du}. We are not aware of results on prescribing several derivatives of $\nu$ at one point of the spectrum. The cone $\cM$ belongs to the truncated moment problem on a discrete set. The substitution $X=1/(\beta-n)$ relates it to the problem on $\Z$, which was recently studied by Infusino and Onnis \cite{IO}, after the case of $\mathbb N_0$ and of discrete sets bounded below had been treated in \cite{IKLS}. In particular, the pairing of neighbouring zeros in \eqref{pairs} is known for nonnegative polynomials on $\Z$, and the minimal next moment studied in \cite{IO} is the analogue of our number $M$. What is new here is the connection with Hill's equation beyond the leading order.

\subsection*{Notation}
Constants $C,c$ and $O(\cdot)$ may depend on $\alpha,D,b,m$ and on fixed index sets, but not on $N$. Fourier series on $\R/\pi\Z$ use the basis $e^{2ilu}$, $\n\cdot$ is the $L^2$ norm for the normalized measure $du/\pi$, and $\langle\cdot\rangle$ is the mean. A polynomial $T=\sum T_kX^k$ is identified with its coefficient vector, and $T\cdot b=\sum_kT_kb_k$, so that $T\cdot \mm(X)=T(X)$.

\section{The comparison family}\label{sec:fam}
Fix a finite set $J\subset\Z$ with $g=|J|\ge1$. We write $n_j=N+j$ and $\tau=1/K$, so that $K-n_j=d_j$ and $1-\tau d_j=n_j\tau$. We construct potentials with parameters $r=(r_j)_{j\in J}$, $r_j\ge0$ small, and phases $\varphi\in(\R/2\pi\Z)^J$. Instead of $\rho$ we use the spectral variable $z$ with
\[
\rho^2=E_0+K^2s(z)^2,\qquad s(z)=\sqrt{1+2\tau z},
\]
where $E_0$ will be chosen below. For centres $c_j$ near $-d_j$ let
\[
\Xi(z)=\prod_{j\in J}\sqrt{(z-c_j)^2-r_j^2},\qquad \Xi_j(z)=\prod_{i\ne j}\sqrt{(z-c_i)^2-r_i^2},
\]
each root being the branch that behaves like $z-c_i$ away from the cut $[c_i-r_i,c_i+r_i]$. For $P$ analytic near the cuts put
\[
I_j(P)=\frac1{2\pi i}\oint_j\frac{P(w)}{\Xi(w)}\,dw=\Big\langle\frac{P(\mu_j)}{\Xi_j(\mu_j)}\Big\rangle_{\theta_j},\qquad\mu_j=c_j+r_j\cos\theta_j ,
\]
where $\oint_j$ is a small circle around the $j$th cut and $\langle\cdot\rangle_{\theta_j}$ is the mean over $\theta_j\in[0,2\pi]$. On fixed circles the first expression is analytic in the $c_i$ and in $r_i^2$. For a polynomial $P$ of degree less than $g$, moving the contour to infinity gives
\begin{equation}\label{big}
\sum_jI_j(P)=[P]:=\text{the coefficient of }z^{g-1}\text{ in }P.
\end{equation}

\subsection{The periods}
\begin{lemma}\label{periods}
Let $H_j(w)=\tau^{-1}\big((1-\tau d_j)/s(w)-1\big)$, which is analytic in $(\tau,w)$ near $\tau=0$, with $H_j|_{\tau=0}=-w-d_j$. For small $\tau$ and $r$ the $g$ equations
\begin{equation}\label{per}
\sum_jI_j(PH_j)=0\qquad(\deg P<g)
\end{equation}
have a unique solution $c=c(\tau,r^2)$ near $(-d_j)$. It is analytic in $(\tau,r^2)$, and $c_j(\tau,0)=-d_j+\tau d_j^2/2$. Equivalently
\begin{equation}\label{per2}
\sum_j(1-\tau d_j)\,I_j(P/s)=[P]\qquad(\deg P<g).
\end{equation}
\end{lemma}
\begin{proof}
At $r=0$ we have $I_j(PH_j)=P(c_j)H_j(c_j)/\prod_{i\ne j}(c_j-c_i)$. We use the basis $P_k=\prod_{i\ne k}(w+d_i)$. At $\tau=0$, $r=0$, $c=(-d_j)$ the equations hold, and the derivative of the $k$th equation with respect to $c_j$ is $-\delta_{jk}$. The implicit function theorem gives the solution. At $r=0$ it is determined by $H_j(c_j)=0$, that is, $s(c_j)=1-\tau d_j$. The second form follows from \eqref{big}.
\end{proof}

The point of the lemma is that \eqref{per2}, which expresses that the potentials below have period $\pi$, is degenerate at $\tau=0$, where it reduces to the identity \eqref{big}. Passing to \eqref{per} removes this degeneracy.

\subsection{The flow and the potential}
Consider the system
\begin{equation}\label{flow}
\theta_j'=2K\,\frac{s(\mu_j)\Xi_j(\mu_j)}{\prod_{i\ne j}(\mu_j-\mu_i)},\qquad\mu_j=c_j+r_j\cos\theta_j .
\end{equation}
The $\mu_j$ stay in disjoint intervals, and the right side is positive. For a function $P$ put
\[
\cA_P(\theta)=\sum_j\int_0^{\theta_j}\frac{P(\mu_j)}{s(\mu_j)\Xi_j(\mu_j)}\,d\theta_j .
\]
If $P$ is a polynomial of degree less than $g$, Lagrange interpolation gives $\frac d{dx}\cA_P=2K[P]$ along \eqref{flow}. Let $\cC$ be the matrix with entries $I_j(P/s)$, where $P$ runs through the monomials of degree less than $g$. It is invertible for small parameters, and by \eqref{per2} it maps the vector $(n_j/K)_j$ to $([P])_P$. Therefore $\cC^{-1}\cA(\theta)=\theta+\Phi(\theta)$ moves with constant velocity $(2n_j)_j$, and $\Phi$ is $2\pi$-periodic in each variable, analytic in a fixed complex strip and $O(|r|)$ there. So the solutions of \eqref{flow} are given by
\begin{equation}\label{lin}
\theta+\Phi(\theta)=2(n_j)_jx+\varphi,\qquad\varphi\in(\R/2\pi\Z)^J .
\end{equation}
In particular the $\mu_j$ are $\pi$-periodic in $x$, and $\theta_j$ increases by $2\pi n_j$ over a period. Let
\[
F(z,x)=\prod_j(z-\mu_j(x)),\qquad V=-E_0+4K\sum_j(\mu_j-c_j).
\]

\begin{lemma}\label{square}
With derivatives in $x$, $\ \tfrac12FF''-\tfrac14F'^2+(\rho^2+V)F^2=K^2s(z)^2\Xi(z)^2$.
\end{lemma}
\begin{proof}
Let $\Delta$ be the difference of the two sides, a polynomial in $z$. Since $F''$ and $F'$ have degree at most $g-1$, comparing the coefficients of $z^{2g+1}$ and $z^{2g}$ shows that $\Delta$ has degree at most $2g-1$. At $z=\mu_j$ we have $F=0$ and, by \eqref{flow}, $\frac14F'^2=\frac14\mu_j'^2\prod_{i\ne j}(\mu_j-\mu_i)^2=K^2s^2\Xi_j^2r_j^2\sin^2\theta_j=-K^2s^2\Xi^2$, so $\Delta(\mu_j(x),x)=0$. Moreover
\[
\partial_x\Delta=F\cdot\big(\tfrac12F'''+2(\rho^2+V)F'+V'F\big)
\]
vanishes at $z=\mu_j$. Differentiating $\Delta(\mu_j(x),x)=0$ we get $\mu_j'\,\partial_z\Delta(\mu_j,x)=0$. If all $r_j>0$, then for all but finitely many $x$ in a period every $\mu_j$ is a double zero of $\Delta$, hence $\Delta=0$. The general case follows by continuity.
\end{proof}

By Lemma~\ref{square}, for real $z$ near $0$ the functions $\sqrt{F/\Xi}\,\exp\big(\pm i\int Ks\Xi/F\,dx\big)$ solve \eqref{hill}; note that $F/\Xi>0$ there. So the rotation number is the mean of $Ks\Xi/F$. By partial fractions $1/F=\sum_j\theta_j'/\big(2Ks(\mu_j)\Xi_j(\mu_j)(z-\mu_j)\big)$, and $\theta_j$ makes $n_j$ turns. Hence $\nu(\rho)=k(z)$ with
\begin{equation}\label{k}
k(z)=Ks(z)\Xi(z)\sum_j(1-\tau d_j)\,I_j\Big(\frac1{s(w)(z-w)}\Big).
\end{equation}
Since $\sum_jI_j(1/(z-w))=1/\Xi(z)$, this can be written as
\begin{equation}\label{k2}
k(z)-K=\frac{s(z)-1}\tau+s(z)\Xi(z)\sum_jI_j\Big(\frac{H_j(w)}{z-w}\Big),
\end{equation}
which is jointly analytic in $(\tau,r^2,z)$ near $(0,0,0)$. For $\tau=0$ and $r=0$ it equals $z$. So there is a unique analytic $z_0=z_0(\tau,r^2)=O(|r|^2)$ with $k(z_0)=K$, and we set $E_0=p^2-K^2-2Kz_0$. Then $\rho=p$ corresponds to $z=z_0$, the potential is matched, and
\begin{equation}\label{nup}
\nu(p+t)=k\Big(z_0+\frac{pt+t^2/2}K\Big).
\end{equation}

\subsection{The data of the family}
We scale the parameters as
\begin{equation}\label{w}
r_j^2=e\,d_j^2\,w_j,\qquad w=(w_j)_{j\in J},
\end{equation}
and denote by $B_J(e,w)$ the vector \eqref{b} of the potential just constructed. The functions entering \eqref{nup} depend on $\tau=e/(1+eD)$ and $r^2$ only, so $B_J$ does not depend on the phases $\varphi$. It is defined by the same formulas for $w_j<0$, as an algebraic expression.

\begin{lemma}\label{BJ}
\textup{(i)} For $w$ in a bounded set, $B_J$ is analytic in $(e,w)$ near $e=0$. Moreover
\[
B_J(0,w)=\sum_jw_j\mm(X_j),\qquad D_w^2B_J(e,w)=O(e).
\]
\textup{(ii)} If $w_i=0$ for some $i$ and $g\ge2$, then $B_J(e,w)=B_{J\setminus\{i\}}(e,w')$, where $w'$ is $w$ without $w_i$.

\textup{(iii)} For $w$ in a bounded subset of $[0,\infty)^J$ and small $e$ the potentials satisfy $V=2pD+O(\sqrt p)$ and $V'=O(p^{3/2})$. In particular they are positive for large $N$.
\end{lemma}
\begin{proof}
(i) Let $\sigma(t)=\nu(p+t)-K$. By \eqref{nup}, $\sigma$ is analytic in $(e,ew,t)$, vanishes at $t=0$, and equals $t$ at $e=0$. So $(\sigma-t)/(et)$ is analytic. As $w$ enters through $ew$, two derivatives in $w$ produce $e^2$ in $\sigma$ and $e$ in $B_J$. For the value at $e=0$ we need $\sigma$ to first order in $e$. The free part is $\sqrt{K^2+2pt+t^2}-K=t-eDt+O(e^2)$. The part linear in $r^2$ at $\tau=0$ is found from \eqref{k2}: to first order, $k(z)-K=z-\sum_j\frac{r_j^2}2\frac1{z+d_j}$ (see also \eqref{slit} below), so that $\sigma=t+\sum_j\frac{r_j^2}2\big(\frac1{d_j}-\frac1{t+d_j}\big)$. With \eqref{w} this contributes $\frac12\sum_jw_j\frac{d_j}{d_j+t}$ to $(\sigma-t)/(et)+D$. Now apply $2(-1)^k[t^k]$.

(ii) If $r_i=0$, then taking $P=(w-c_i)\widetilde P$ in \eqref{per} gives the equations \eqref{per} for $J\setminus\{i\}$, so the other centres are the same. In \eqref{flow} the factor $\mu_j-c_i$ cancels, and in $F/\Xi$ the factor $z-c_i$ cancels. So the potential is the same.

(iii) We have $E_0=-2pD+O(1)$, $4K\sum_jr_j\cos\theta_j=O(p\sqrt e)$ and $\theta_j'=O(p)$.
\end{proof}

\section{The phase coordinate}\label{sec:phase}
Let $V$ be a matched potential. As $K\notin\Z$, there is a complex Bloch solution $\psi$ of \eqref{hill} at $\rho=p$ with multiplier $e^{i\pi K}$. Its real and imaginary parts are linearly independent, so $\psi$ has no zeros and its argument is strictly monotone. Over a period it changes by $\pm\pi K$, by the definition of $\nu$, and by $\pi K$ modulo $2\pi$, by the choice of the multiplier. As $K\notin\Z$, it increases by exactly $\pi K$. We write $\arg\psi=Ku$ and
\[
a(u)=\frac{dx}{du}=1+h(u).
\]
Then $a>0$ is $\pi$-periodic with mean $1$, and $h$ has mean zero. If $y(x)=\sqrt a\,Z(u)$, then \eqref{hill} with $\rho=p+t$ becomes \eqref{Zeq}, and conversely
\begin{equation}\label{rec}
V(x(u))=\frac{K^2}{a^2}-\frac{a''}{2a^3}+\frac{3a'^2}{4a^4}-p^2 .
\end{equation}
The change of variables does not affect the rotation number, because both variables advance by $\pi$ over a period. Therefore $b_p(V)$ is a function of $h$, which we write as $b(h)$. (The origin of $u$ is arbitrary, and $b(h)$ is invariant under translations.) By \eqref{rec} every smooth $h$ with mean zero and $1+h>0$ comes from a matched potential.

For the comparison family $Ks\Xi/F$ is the phase derivative, so that
\begin{equation}\label{afam}
a=\frac{F(z_0,x(u))}{s(z_0)\Xi(z_0)} .
\end{equation}
\begin{lemma}\label{cover}
There are $\delta_0>0$ and $N_0$, depending only on $J,\alpha,D$, such that for $N\ge N_0$ and all $\zeta\in\C^J$ with $|\zeta|\le\delta_0$ some member of the comparison family has $\widehat h(n_j)=\zeta_j$ for $j\in J$. Its parameters satisfy
\begin{equation}\label{coef}
\zeta_j=-\frac{r_je^{i\varphi_j'}}{2(d_j-\tau d_j^2/2)}+O(|r|^2),
\end{equation}
where $\varphi'$ are phases. Moreover $\n h_{L^\infty}=O(|\zeta|)$ and $h=2\Rea\sum_j\zeta_je^{2in_ju}+O(|\zeta|^2)$ in $L^\infty$, uniformly in $N$.
\end{lemma}
\begin{proof}
We have to express $\theta$ through $u$ instead of $x$ without losing powers of $N$. Let $P_z(w)=1/(z-w)$. By partial fractions $\frac d{dx}\cA_{P_z}=2K/F(z,x)$ along \eqref{flow}, so by \eqref{afam}
\[
Ku=\tfrac12s(z_0)\Xi(z_0)\,\big[\cA_{P_{z_0}}(\theta(x))-\cA_{P_{z_0}}(\theta(0))\big].
\]
Let $\ell=(I_j(P_{z_0}/s))_j$. Then $\Psi=\cA_{P_{z_0}}-\ell\cdot(\theta+\Phi)$ is periodic in $\theta$ and $O(|r|)$, and the linear part contributes $\frac12s\Xi\,\ell\cdot2(n_j)x=k(z_0)x=Kx$ by \eqref{k}. Hence $K(u-x)$ is the difference of the values of $\frac12s(z_0)\Xi(z_0)\Psi$ at $\theta(x)$ and $\theta(0)$. Inserting $x$ from this into \eqref{lin} we get
\[
\theta+\Phi(\theta)+\frac{(n_j)_j}Ks(z_0)\Xi(z_0)\Psi(\theta)=\vartheta,\qquad\vartheta_j=2n_ju+\varphi_j',
\]
with new constant phases $\varphi'$. The coefficients $n_j/K$ are bounded. This equation determines $\theta$ as a function of $\vartheta$ alone, and with \eqref{afam} also $h$. Every $\varphi'$ occurs: given $\varphi'$, solve the equation at $u=0$ for $\theta(0)$ and choose $\varphi=\theta(0)+\Phi(\theta(0))$.

The functions $\Phi$ and $\Psi$ are obtained by integrating analytic functions of $r_j\cos\theta_j$ and removing the means. An integrated monomial $r_j^l\cos^l\theta_j$ is a combination of $r_j^l\sin k\theta_j$ with $1\le k\le l$ and $l-k$ even, hence a polynomial in $\omega_j=r_je^{i\theta_j}$ and $\overline{\omega_j}$. So $\Phi,\Psi$ are analytic functions of $(\omega,\overline\omega)$ that vanish at $0$, and by the implicit function theorem $\omega$ is an analytic function of $\Omega_j=r_je^{i\vartheta_j}$ and $\overline{\Omega_j}$, with $\omega=\Omega+O(|\Omega|^2)$. All radii of convergence are uniform in $N$. Expanding \eqref{afam} we obtain
\[
h=-\sum_j\frac{\Rea\Omega_j}{d_j-\tau d_j^2/2}+O(|\Omega|^2),
\]
as a convergent power series, since $z_0=O(|r|^2)$ and $-c_j=d_j-\tau d_j^2/2+O(|r|^2)$. This gives \eqref{coef} with a remainder that is analytic in the parameters $\xi_j=r_je^{i\varphi_j'}$ and their conjugates and has derivative $O(|\xi|)$. These bounds are uniform in $N$, because the coefficient at the frequency $n_j$ is a partial sum of an absolutely convergent power series. The inverse function theorem on a ball of fixed radius completes the proof.
\end{proof}

Note that for a member of the family $|\widehat h(n_j)|^2=\frac e4w_j(1+O(e))+O(e^{3/2})$ if $w$ is bounded. In particular, coefficients of size $O(\sqrt e)$ correspond to bounded weights.

\section{Estimates for arbitrary potentials}\label{sec:unif}
We now study $b(h)$ for general $h\in L^2(\R/\pi\Z)$ with mean zero. For the statement of analyticity we also allow complex-valued $h$, with $b(h)$ defined by the recursion in the following proof.

\begin{lemma}\label{unif}
There are $\delta_1>0$ and $N_1$ such that $\cB(h):=e\,b(h)$ is analytic and bounded on $\{h\in L^2:\langle h\rangle=0,\ \n h\le\delta_1\}$, uniformly in $N\ge N_1$. In particular its derivatives of each order at $\n h\le\delta_1/2$ are bounded uniformly in $N$ as multilinear forms on $L^2$. Moreover $b(0)=O(e)$, $D\cB(0)=0$, and
\begin{equation}\label{quad}
\tfrac12D^2\cB(0)[v,v]=4\sum_{l>0}\mm(X_{l-N})v_lv_{-l}+O(e\n v^2).
\end{equation}
\end{lemma}
\begin{proof}
Write $Z=e^{i(K+\sigma)u}f$ with $f_0=1$, $G=(1+h)^2$ and $\Lambda=t+et^2/2$. Then \eqref{Zeq} is equivalent to
\begin{align}
(1+eD)\sigma+\tfrac e2\sigma^2&=\Lambda\,(Gf)_0,\label{zero}\\
\big[2el(K+l)+e(K+2l)\sigma+\tfrac e2\sigma^2\big]f_l&=\Lambda\,(Gf)_l\qquad(l\ne0).\label{modes}
\end{align}
We solve for the Taylor coefficients in $t$ of $\sigma$ and $f$ recursively, starting from $\sigma=0$, $f=1$ at $t=0$. For real $h$ this gives the Taylor series of $\sigma(t)=\nu(p+t)-K$. We need the Fourier multipliers
\[
\frac1{2el(K+l)}=\frac p{2K}\Big(\frac1l-\frac1{K+l}\Big),\qquad\frac{K+2l}{2l(K+l)}=\frac12\Big(\frac1l+\frac1{K+l}\Big)\qquad(l\ne0).
\]
The kernel $\sum_{l\ne0}e^{2ilu}/l$ is a bounded sawtooth function. With $l=j-N$ we have $K+l=\beta+j$, so $\sum_{l\neq0}e^{2ilu}/(K+l)$ is, up to a factor of modulus one and one bounded term, the series $\sum_je^{2iju}/(\beta+j)$, which is also a bounded function as $\beta\notin\Z$. (The term $\frac e2\sigma^2f_l$ in \eqref{modes} only requires the first multiplier, with an extra factor $e$.) Both multipliers therefore map $L^1$ to $L^\infty$ with bounds independent of $N$. Since $\n G_{L^1}\le(1+\n h)^2$, each Taylor coefficient of $f$ is bounded in $L^\infty$ and is a polynomial in $G\in L^1$ with uniformly bounded coefficients. The same holds for $\sigma$, and $e\,b_k=2(-1)^k[t^k]\big((\sigma-t)/t+eD\big)$. This proves the first claim, and the second follows from Cauchy's estimates.

For $h=0$ we have $\sigma=\sigma_0:=\sqrt{K^2+2pt+t^2}-K=t-eDt+O(e^2)$, so $b(0)=O(e)$. By translation invariance $D\cB(0)v$ depends only on $v_0=0$, and the second derivative is diagonal in the Fourier basis. To compute it, let $\kappa=K+\sigma_0$. First order perturbation theory gives $f_l=\frac{p\Lambda}{l(\kappa+l)}\,v_l+\dots$ for $l\ne0$, and at second order
\begin{equation}\label{A}
\frac{\delta\sigma}t=\sum_{l>0}A_l(t)v_lv_{-l},\qquad A_l(t)=\frac{1+et/2}{1+e(D+\sigma_0)}\Big(2+\frac{4p\Lambda}{l^2-\kappa^2}\Big).
\end{equation}
Let $d=K-l$, so that $|d|\ge\operatorname{dist}(\beta,\Z)$ for all $l$. Since $\sigma_0=t+O(e)$ and $\frac{2p}{\kappa+l}-1=O(e(1+|d|))$ for $l>0$, we get
\begin{equation}\label{Alim}
A_l(t)=2-\frac{2t}{d+t}+O(e)=\frac{2d}{d+t}+O(e),
\end{equation}
uniformly in $l>0$ and $|t|\le t_0$. As $2(-1)^k[t^k]\frac{2d}{d+t}=4d^{-k}$ and $d=d_{l-N}$, this is \eqref{quad}.
\end{proof}

The coefficient of $t$ in \eqref{zero} gives $(1+eD)\nu'(p)=\langle(1+h)^2\rangle=1+\n h^2$ for real $h$, hence
\begin{equation}\label{mass}
\n h^2=\tfrac e2b_{p,0}+O(e^2(1+|b_{p,0}|)).
\end{equation}
So for matched potentials with bounded $b_{p,0}$ we have $\n h=O(\sqrt e)$, whatever the potential is, and Lemma~\ref{unif} applies to them. It yields
\begin{equation}\label{lead}
b_p(V)=\frac4e\sum_{l>0}|h_l|^2\mm(X_{l-N})+O(\sqrt e).
\end{equation}

\section{The comparison lemma}\label{sec:comp}
\begin{lemma}\label{range}
Let $h_*$ belong to a member of the comparison family for $J$ with weights $w$ in a bounded subset of $[0,\infty)^J$, and let $g<m$. For small $e$, the matrix $D_wB_J(e,w)$ has rank $g$ and
\[
\im D b(h_*)\subset\im D_wB_J(e,w).
\]
\end{lemma}
\begin{proof}
The rank is $g$ because the columns of $D_wB_J(0,w)$ are $\mm(X_j)$, $j\in J$, which are linearly independent. Suppose first that all $w_j>0$. By first order perturbation theory the derivative of $\nu(\rho)$ with respect to $V$, in the direction $\delta V$, is a multiple of $\int_0^\pi|\psi_\rho|^2\delta V\,dx$, where $\psi_\rho$ is the Bloch solution, and $|\psi_\rho|^2$ is a multiple of $F(z,\cdot)$ with $z=z(\rho)$. As $F$ is a polynomial of degree $g$ in $z$, the derivatives at $V_*$ of all the numbers $\nu(p),\nu'(p),\dots,\nu^{(m)}(p)$ are linear combinations of the $g+1$ functionals given by the coefficients of $F$. The derivative of $\nu(p)$ is not zero. Hence on its kernel the derivatives of $\nu',\dots,\nu^{(m)}$ span a space of dimension at most $g$. By \eqref{rec} every smooth variation of $h$ with mean zero comes from a variation of $V$ in this kernel. So $Db(h_*)$ has rank at most $g$ on smooth functions, and by density on $L^2$. Varying $w$ with fixed phases we obtain smooth variations of $h_*$ whose images are the $g$ independent columns of $D_wB_J(e,w)$. This proves the claim with equality. If some $w_j=0$, we approximate $w$ by positive weights. Both $Db(h_*)$ and $D_wB_J$ are continuous, and the ranges of the latter are $g$-dimensional and converge.
\end{proof}

Now let $J\supset I$ with $|J|=g<m$, and let $b=4\sum_{i\in I}q_i\mm(X_i)$ with $q_i>0$. By Lemma~\ref{BJ}(i) and the invertibility of Vandermonde matrices there is a unique analytic function $w^*(e)$ near $e=0$ such that the first $g$ coordinates of $B_J(e,w^*(e))$ and $b$ agree and $w^*_i(0)=4q_i$ for $i\in I$, $w^*_j(0)=0$ for $j\in J\setminus I$. Put
\begin{equation}\label{R}
R_J(e)=b-B_J(e,w^*(e)),\qquad R_J(0)=0 .
\end{equation}

\begin{lemma}[Comparison lemma]\label{comp}
Let $C_0$ be fixed, let $V$ be matched with $\delta:=|b_p(V)-b|\le C_0$, and let $h$ be its phase function. Let $h_*$ be the comparison function with $\widehat{h_*}(n_j)=\widehat h(n_j)$ for $j\in J$, and set $v=h-h_*$, $\varsigma=\n v/\sqrt e$. Then $\varsigma=O(1)$. For every polynomial $T$ of degree less than $m$ with $T(X_j)=0$ for $j\in J$ there is $T_e=T+O(e)$, which differs from $T$ only in the coefficients of $1,X,\dots,X^{g-1}$, such that
\begin{equation}\label{ident}
T_e\cdot(b_p(V)-b)+T\cdot R_J(e)=\frac4e\sum_{l>0,\ l\notin N+J}T(X_{l-N})|v_l|^2+O\big(\sqrt e\,\varsigma^2+e(\varsigma+\delta)^2\big).
\end{equation}
This holds for all large $N$. The polynomial $T_e$ may depend on $V$, but the constants, the bound for $T_e-T$ and the threshold for $N$ depend only on $\alpha,D,J,b,T$ and $C_0$.
\end{lemma}
\begin{proof}
By \eqref{mass}, $\n h=O(\sqrt e)$. By Lemma~\ref{cover}, $h_*$ exists, $\n{h_*}=O(\sqrt e)$, and its weights $w$ are bounded. So $\varsigma=O(1)$, and $v_l=0$ for $|l|\in N+J$. We expand $b$ at $h_*$. Lemma~\ref{unif} gives
\begin{equation}\label{ex1}
b_p(V)=B_J(e,w)+Db(h_*)v+\tfrac12D^2b(h_*)[v,v]+O(\sqrt e\,\varsigma^3).
\end{equation}
Since $D\cB(0)=0$, we have $|Db(h_*)v|\le Ce^{-1}\n{h_*}\n v\le C\,\varsigma$. The quadratic term is $O(\varsigma^2)$. Hence $|b_p(V)-B_J(e,w)|=O(\varsigma)$. The first $g$ coordinates of $B_J(e,\cdot)$ are a fixed invertible linear map plus a perturbation with derivative $O(e)$. Comparing them for $w$ and $w^*(e)$ we find $|w-w^*(e)|=O(\varsigma+\delta)$.

Because $T\cdot D_wB_J(0,w)=0$, we can change the first $g$ coefficients of $T$ by $O(e)$ so that the resulting $T_e$ satisfies $T_e\cdot D_wB_J(e,w)=0$. By Lemma~\ref{range}, $T_e\cdot Db(h_*)=0$ as well. Therefore, by \eqref{ex1},
\[
T_e\cdot\big(b_p(V)-B_J(e,w)\big)=\tfrac12T_e\cdot D^2b(h_*)[v,v]+O(\sqrt e\,\varsigma^3).
\]
Here we may replace $D^2b(h_*)$ by $D^2b(0)$ with an error $O(e^{-1}\n{h_*}\n v^2)=O(\sqrt e\,\varsigma^2)$ and $T_e$ by $T$ with an error $O(e\,\varsigma^2)$, and then use \eqref{quad}. This gives the right side of \eqref{ident}. On the left side we expand $B_J(e,\cdot)$ at $w$; here $w^*(e)$ may have negative components, and we use the algebraic extension of $B_J$. As $T_e\cdot D_wB_J(e,w)=0$ and $D_w^2B_J=O(e)$, we have $T_e\cdot(B_J(e,w^*)-B_J(e,w))=O(e(\varsigma+\delta)^2)$. Finally $T_e\cdot R_J=T\cdot R_J$, because the first $g$ coordinates of $R_J$ vanish.
\end{proof}

The unknown part $v$ of the potential enters \eqref{ident} only through a sum that is nonnegative if $T\ge0$ on $\mathcal S$, and through errors that are small compared with this sum if $T$ is strictly positive on the remaining nodes. No frequency of $v$ has been discarded.

\section{The descent}\label{sec:desc}
\subsection{One step}
For $J\supset I$ as above let
\[
\mathcal S_J=\mathcal S\setminus\{X_j:j\in J\},\qquad\cN_J=\{T:\deg T<m,\ T(X_j)=0\ \text{for }j\in J\},
\]
let $E_X\in\cN_J^*$ denote the evaluation at $X$, and let $\cC_J\subset\cN_J^*$ be the convex cone generated by $E_X$, $X\in \mathcal S_J$. The space $\cN_J$ consists of the multiples of $\prod_J(X-X_j)$ and has dimension $m-g$. Therefore any $m-g$ evaluations at distinct points of $\mathcal S_J$ are linearly independent. We call $J$ \emph{admissible} if $|J|<m$ and
\begin{enumerate}[label=(A\arabic*)]
\item there is $T_0\in\cN_J$ with $T_0\ge c>0$ on $\mathcal S_J$;
\item there are $\ell\ge0$ and $c>0$ with $w_j^*(e)\ge ce^\ell$ for all $j\in J$ and small $e>0$.
\end{enumerate}
By (A1) the set $\{E_X/T_0(X):X\in \mathcal S_J\}$ is compact and its convex hull does not contain $0$, so $\cC_J$ is closed.

If $R_J\equiv0$, then the comparison potentials with weights $w^*(e)$ are exact solutions, and they are regular by (A2) and Lemma~\ref{BJ}(iii). Otherwise let
\[
R_J(e)=e^LR_L+O(e^{L+1}),\qquad R_L\ne0,\quad L\ge1 ,
\]
and let $\varrho\in\cN_J^*$ be the functional $T\mapsto T\cdot R_L$. It is not zero: otherwise $R_L$ would be a combination of the vectors $\mm(X_j)$, $j\in J$, and since its first $g$ coordinates vanish, it would be zero.

\begin{proposition}\label{step}
Let $J$ be admissible with an exponent $\ell<L$ in \textup{(A2)}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\varrho\notin\cC_J$, then $|b_p(V)-b|\ge ce^L$ for all large $N$ and all matched $V$.
\item If $\varrho$ is an interior point of $\cC_J$, then for all large $N$ there are regular exact solutions.
\item If $\varrho\in\partial\cC_J$, there is a unique measure $\lambda\ge0$ on $\mathcal S_J$ with $\varrho=\int E_X\,d\lambda$, and its support is finite and not empty. If $\lambda(\{0\})=0$, let $J'$ be the union of $J$ and the indices in the support of $\lambda$. Then $J'$ is admissible with the exponent $L$, and $R_{J'}(e)=O(e^{L+1})$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Suppose that along a sequence $\delta=|b_p(V)-b|=o(e^L)$. Lemma~\ref{comp} with $T_0$ gives $4c\,\varsigma^2\le C(e^L+\delta)+C(\sqrt e\,\varsigma^2+e(\varsigma+\delta)^2)$, so $\varsigma^2=O(e^L)$. For general $T\in\cN_J$ we divide \eqref{ident} by $e^L$ and obtain
\[
\varrho(T)=\frac4{e^{L+1}}\sum_{l>0,\,l\notin N+J}T(X_{l-N})|v_l|^2+o(1).
\]
The measures on the right have bounded mass. So $\varrho$ is a limit of elements of the closed cone $\cC_J$, a contradiction.

(ii) The convex cone generated by the $E_X$ with $X\in \mathcal S_J\setminus\{0\}$ has closure $\cC_J$, hence it has the same interior. We subtract from $\varrho$ small multiples of $m-g$ evaluations at points of $\mathcal S_J\setminus\{0\}$ and represent the rest by finitely many such points. So there are a finite set $A\subset\Z\setminus J$ with $|A|\ge m-g$ and numbers $\lambda_j>0$ with $\varrho=\sum_{j\in A}\lambda_jE_{X_j}$ on $\cN_J$. Hence $R_L=\sum_{j\in J}\eta_j\mm(X_j)+\sum_{j\in A}\lambda_j\mm(X_j)$ with real $\eta_j$, and the vectors $\mm(X_j)$, $j\in J\cup A$, span $\R^m$. Consider
\[
\Phi(e,\eta,\lambda)=e^{-L}\big[B_{J\cup A}\big(e,(w^*(e)+e^L\eta,\ e^L\lambda)\big)-b\big].
\]
By Lemma~\ref{BJ}, parts (i) and (ii), $\Phi$ is analytic near $e=0$ and $\Phi(0,\eta,\lambda)=-R_L+\sum_J\eta_j\mm(X_j)+\sum_A\lambda_j\mm(X_j)$. The implicit function theorem gives solutions of $\Phi=0$ for small $e$, with $\eta$ and $\lambda$ close to the values above. The weights are positive, because $w_j^*\ge ce^\ell$ with $\ell<L$.

(iii) Since $\varrho$ is on the boundary of a closed convex cone, there is $H\in\cN_J$, $H\ne0$, with $H\ge0$ on $\mathcal S_J$ and $\varrho(H)=0$. A representing measure exists and is carried by the zeros of $H$ in $\mathcal S_J$. As $\deg H<m$ and $H$ vanishes at $X_j$, $j\in J$, there are at most $m-g-1$ of them. The evaluations at these points are independent, so $\lambda$ is unique, and $\lambda\ne0$. This also gives $|J'|<m$.

Let $\lambda(\{0\})=0$. If $H(0)=0$, the order of this zero is an even number $2k$, because $0$ is accumulated by points of $\mathcal S$ from both sides. Then $H_1=X^{-2k}H$ is in $\cN_J$ and is nonnegative on $\mathcal S_J$ with $H_1(0)>0$. Let $Z$ be the set of zeros of $H_1$ in $\mathcal S_J$ that are not in the support of $\lambda$. There is a polynomial $E$ of degree less than $m$ that vanishes on $\{X_j:j\in J'\}$ and equals $1$ on $Z$. For small $\kappa>0$ the polynomial $T_0=H_1+\kappa E$ is bounded below by a positive constant on $\mathcal S_{J'}$, since $Z$ is finite and $H_1$ is bounded below on the compact set $\mathcal S_J$ without neighbourhoods of its (isolated) zeros. This is (A1).

For (A2) we solve for the first $|J'|$ coordinates. With $J'=J\cup A$, $A$ being the support of $\lambda$, the equation $\Phi=0$ restricted to these coordinates has a solution near $(\eta,\lambda)$ as in (ii), because the restricted vectors $\mm(X_j)$, $j\in J'$, are linearly independent. By uniqueness $w^*_{J'}(e)=(w^*(e)+e^L(\eta+O(e)),\,e^L(\lambda+O(e)))$. So (A2) holds with the exponent $L$. Moreover $\Phi(0,\eta,\lambda)=0$ in \emph{all} $m$ coordinates, and hence $R_{J'}=-e^L\Phi=O(e^{L+1})$.
\end{proof}

\subsection{The initial step}\label{ss:init}
The same dichotomy applies to $b$ itself. If $b\notin\cM$, then \eqref{lead} and the closedness of $\cM$ show that $|b_p(V)-b|\ge c$; note that $b_{p,0}$ is bounded if $b_p(V)$ is close to $b$. If $b$ is an interior point of $\cM$, we argue as in (ii), with $J=\emptyset$: write $b=\sum_{j\in A}\lambda_j\mm(X_j)$ with $\lambda_j>0$ and spanning vectors, and solve $B_A(e,\lambda)=b$ by the implicit function theorem. Now let $b\in\partial\cM$. There is $H\ne0$ with $\deg H<m$, $H\ge0$ on $\mathcal S$ and $H\cdot b=0$. Every representing measure of $b$ is carried by the at most $m-1$ zeros of $H$, and the vectors $\mm(X)$ at these points are linearly independent. So the measure is unique. If $b=0$, then \eqref{mass} and $(1+eD)\nu'(p)\ge1$ give $b_{p,0}\ge2D^2/(p+D)$ for every matched potential, which is a lower bound with $L=1$. If $b\ne0$ and the measure does not charge $0$, then $b$ has the form \eqref{target} with $|I|<m$. As in (iii) we see that $J=I$ satisfies (A1), and (A2) holds with $\ell=0$ because $w_i^*(0)=4q_i>0$.

\begin{lemma}\label{small}
Let $J$ be admissible with $m-|J|\le2$. Then in case \textup{(iii)} of Proposition~\ref{step} the measure $\lambda$ does not charge $0$.
\end{lemma}
\begin{proof}
If $m-|J|=1$, then $\cC_J$ is a closed half-line, whose only boundary point is $0$, but $\varrho\neq0$. If $m-|J|=2$, then $H=\prod_J(X-X_j)\cdot\ell(X)$ with $\deg\ell\le1$. If $\lambda$ charged $0$, then $H(0)=0$, and this would be a simple zero. But $H\ge0$ on $\mathcal S_J$, which accumulates at $0$ from both sides.
\end{proof}

\section{The first correction}\label{sec:first}
For the first step, $J=I$, we need the coefficient of $e$ in $B_I(e,w)$ at $w=4q$, modulo the vectors $\mm(X_i)$. Theorem~\ref{opt} also requires coordinates up to the index $m$. So in this section $\mm(X)$ and $B_I$ may have any number of coordinates.

\begin{proposition}\label{first}
For every polynomial $T$ that is divisible by $Q=\prod_{i\in I}(X-X_i)$,
\[
T\cdot\partial_eB_I(0,4q)=\cL(T),
\]
with $\cL$ from \eqref{L}. Consequently $T\cdot R_I(e)=-e\,\cL(T)+O(e^2)$.
\end{proposition}
\begin{proof}
We have to find the coefficient $F_2(t)$ of $e^2$ in $\sigma(t)/t$ modulo the span of the functions $\chi_i(t):=d_i/(d_i+t)$, $i\in I$, since $2(-1)^k[t^k]\chi_i=2X_i^k$. We write $\equiv$ for equality modulo this span. We expand in powers of $r^2$, with $r_i^2=4ed_i^2q_i$.

\emph{Terms of order zero in $r^2$.} From $2(1+eD)\sigma_0+e\sigma_0^2=2t+et^2$ we get $\sigma_0=t-eDt+e^2Dt(D+t)+O(e^3)$, which contributes $D^2+Dt$.

\emph{Terms linear in $r^2$.} These come from the quadratic form \eqref{A}, because $D\cB(0)=0$. To see this, fix $\tau$. Since $\sigma$ is analytic in $r^2$, the coefficient of $r_i^2$ can be computed with $r_j=0$ for $j\ne i$ and $r_i\to0$. Then $h=O(r_i)$, its modes other than $\pm n_i$ are $O(r_i^2)$, and the terms of $\cB$ of order three and higher are $O(r_i^3)$. By \eqref{coef}, the leading part of $|h_{n_i}|^2$ is $r_i^2/(4(d_i-\tau d_i^2/2)^2)=eq_i(1+O(e))$, and corrections of the factor $1+O(e)$ only multiply the leading term $2\chi_i$. So the contribution is $q_i$ times the coefficient of $e$ in $A_l(t)$ for $l=K-d_i$. With $l^2-K^2=-2(p+D)d+d^2$ we find for $d=d_i$, $\chi=\chi_i$ that this coefficient equals
\[
-(2D+t)\chi-\frac{t^2}{d+t}+\frac{2t(Dd-\frac12(d^2-t^2))}{(d+t)^2}=-2D\chi-2t\chi+\frac{2Dd\,t}{(d+t)^2}=-2d+2d\chi-2D\chi^2 .
\]
Together these terms contribute $\equiv-2\sum_id_iq_i-2D\sum_iq_i\chi_i^2$.

\emph{Terms quadratic in $r^2$.} Now we may put $\tau=0$, where \eqref{k2} reads $k(z)-K=z-\Xi(z)\sum_jI_j\big((w+d_j)/(z-w)\big)$. We denote this function by $\sigma(z)$. By \eqref{big} and $\sum_jI_j(1/(z-w))=1/\Xi(z)$ it equals $\Xi(z)\big(\delta_{|I|,1}-\sum_jd_jI_j(1/(z-w))\big)$. If $z$ approaches the $j$th cut, we pull it through the contour of $I_j$, which produces a residue $1/\Xi(z)$; the remaining expression in brackets is real and continuous across the cut, while $\Xi$ is imaginary there. So $\Rea\sigma=-d_j$ on this cut. Moreover \eqref{per} at $\tau=0$ gives $\sigma(z)=z+O(1/z)$ at infinity. (In other words, $\sigma$ maps the complement of the cuts conformally onto a plane with vertical slits at $-d_j$, as in \cite{MO}.) By Cauchy's formula $\sigma(z)=z+\sum_j\frac1\pi\int\frac{\operatorname{Im}\sigma(x)}{x-z}dx$, the integrals being over the cuts, from above. Near the $j$th cut $\sigma+d_j=\sqrt{(z-c_j)^2-r_j^2}\;G_j(z)$ with $G_j$ analytic and $G_j-1=O(r^2)$. To second order in $\varkappa_j:=r_j^2/2$ this gives
\begin{equation}\label{slit}
\begin{gathered}
\sigma(z)=z-\sum_j\Big[\frac{\varkappa_jG_j(c_j)}{z-c_j}+\frac{\varkappa_j^2}{2(z+d_j)^3}\Big]+O(r^6),\\
c_j=-d_j+\sum_{i\ne j}\frac{\varkappa_i}{d_i-d_j}+O(r^4).
\end{gathered}
\end{equation}
Indeed $\frac1\pi\int\sqrt{r^2-x^2}\,\frac{dx}{x-z}=-\frac{r^2}{2z}-\frac{r^4}{8z^3}-\cdots$, the linear part of $G_j$ contributes only $O(r^6)$, and the formula for $c_j$ follows by comparing the terms of order $r^2$ near $z=-d_j$.

Let $z=z_0+t$ with $\sigma(z_0)=0$, so that $z_0=\sum_j\varkappa_j/d_j+O(r^4)$. The second order part of $\sigma(z_0+t)$ is, up to a constant and multiples of the functions $1/(t+d_j)$,
\[
\sum_j\Big[\frac{\gamma_j}{(t+d_j)^2}-\frac{\varkappa_j^2}{2(t+d_j)^3}\Big],\qquad\gamma_j=\varkappa_j\Big(\sum_i\frac{\varkappa_i}{d_i}-\sum_{i\ne j}\frac{\varkappa_i}{d_i-d_j}\Big).
\]
This function of $t$, including the omitted terms, vanishes at $t=0$. After division by $t$ the terms $1/t$ therefore cancel, and by partial fractions it is
\[
\equiv\sum_j\Big[-\frac{\gamma_j}{d_j(t+d_j)^2}+\frac{\varkappa_j^2}2\Big(\frac1{d_j^2(t+d_j)^2}+\frac1{d_j(t+d_j)^3}\Big)\Big].
\]
Inserting $\varkappa_j=2ed_j^2q_j$ we get $\gamma_j=4e^2d_j^3q_j\big(q_j-\sum_{i\ne j}\frac{d_iq_i}{d_i-d_j}\big)$, and the sum becomes
\[
e^2\sum_j\Big[\Big(-2q_j^2+4q_j\sum_{i\ne j}\frac{q_id_i}{d_i-d_j}\Big)\chi_j^2+2q_j^2\chi_j^3\Big].
\]

Adding the three parts we obtain
\begin{equation}\label{F2}
F_2\equiv D^2+Dt-2\sum_id_iq_i+\sum_i\big(B_i\chi_i^2+2q_i^2\chi_i^3\big).
\end{equation}
Finally $(-1)^k[t^k]\chi_i^2=(k+1)X_i^k$ and $(-1)^k[t^k]\chi_i^3=\binom{k+2}2X_i^k$. For $T(X_i)=0$ the pairings with $T$ are $X_iT'(X_i)$ and $2X_iT'(X_i)+\frac12X_i^2T''(X_i)$, respectively, and \eqref{L} follows. For the last claim note that $w^*(e)-4q=O(e)$ changes $B_I$ by a combination of the $\mm(X_i)$ to first order.
\end{proof}

\section{Proof of the alternative}\label{sec:alt}
\begin{lemma}\label{noacc}
Let $m=4$, $I=\{i\}$ and $J=I$. Then $R_I(e)=eR_1+O(e^2)$ with $R_1\ne0$, and in case \textup{(iii)} of Proposition~\ref{step} the measure $\lambda$ does not charge $0$.
\end{lemma}
\begin{proof}
Write $d=d_i$, $q=q_i$ and $L_0=1-dX$. If $R_1=0$, then $\cL(T)=0$ for all $T\in\cN_I$. If $\varrho\in\partial\cC_I$ and $\lambda(\{0\})>0$, then the polynomial $H$ in the proof of Proposition~\ref{step} is $L_0$ times a polynomial of degree at most two and has a zero of even order at $0$, so $H$ is a multiple of $X^2L_0$. It has no other zeros in $\mathcal S_I$, so that $\varrho=cE_0$ with $c>0$. In both cases, since $\varrho=-\cL$ on $\cN_I$,
\[
\cL(X^2L_0)=\cL(XL_0^2)=0,\qquad\cL(L_0^2)\le0 .
\]
From \eqref{L} we compute
\[
\cL(X^2L_0)=\frac{4q(D-3q)}{d^2},\quad\cL(XL_0^2)=-2D+\frac{4q^2}d,\quad\cL(L_0^2)=2D^2-4dq+4dD+4q^2 .
\]
The first two conditions give $D=3q$ and $d=\frac23q$. But then $\cL(L_0^2)=18q^2-\frac83q^2+8q^2+4q^2>0$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{dich}]
The alternatives exclude each other. By Section~\ref{ss:init} we may assume that $b$ has the form \eqref{target} and that $J=I$ is admissible with $\ell=0$. We apply Proposition~\ref{step} repeatedly. Each time case (iii) occurs, $m-|J|$ decreases and the order of $R_J$ increases, so that the condition $\ell<L$ is preserved. The process stops with an exact solution or a lower bound, provided that $\lambda$ never charges $0$. If $m-|J|\le2$, this is Lemma~\ref{small}. As $|I|\ge1$ and $m\le4$, the only other possibility is $m=4$, $|I|=1$, $J=I$, which is covered by Lemma~\ref{noacc}.

It remains to bound the exponent. It is the order $L$ of the first nonzero Taylor coefficient of some $R_J$, where $I\subset J$ and $|J|<m$. We fix $g=|J|$ and the positions of the elements of $I$ in an enumeration of $J$, and regard $d_1,\dots,d_g$, $D$ and the $q_i$ as independent variables. We claim that each Taylor coefficient of $R_J$ is a vector of rational functions of these variables with rational coefficients, whose denominators are products of factors $d_j$ and $d_i-d_j$. To see this, expand $1/\Xi(w)$ in powers of $r_j^2/(w-c_j)^2$. At each order the $I_j$ are finite sums of residues. Solving \eqref{per} order by order only requires the inverse of the derivative at $\tau=0$, $r=0$, which is minus the identity in the basis used in the proof of Lemma~\ref{periods}. The derivative needed for $z_0$ is $1$, and the computation of $w^*(e)$ requires the inverse of the Vandermonde matrix of the nodes $1/d_j$. The substitutions $\tau=e/(1+eD)$ and $r_j^2=ed_j^2w_j$ preserve the claim.

Let $\mathfrak a_n$ be the ideal in the polynomial ring over $\Q$ generated by the numerators of all components of the coefficients of $e,e^2,\dots,e^n$ in $R_J$. By Hilbert's basis theorem the chain $\mathfrak a_1\subset\mathfrak a_2\subset\cdots$ becomes stationary at some $n_*$. If at an actual parameter point the first $n_*$ coefficients vanish, then all vanish, and $R_J\equiv0$ by analyticity. So the first nonzero coefficient, if there is one, has order at most $n_*$. There are finitely many choices of $m\le4$, $g$ and the positions of $I$, and we let $L_*$ be the largest $n_*$.
\end{proof}

\begin{remark}
For general $m$ the proof shows that the alternative holds, with an exponent bounded in terms of $m$, for every $b$ for which no measure in the process charges $0$. If mass at $0$ occurs, Proposition~\ref{step} gives no conclusion. This case requires frequencies $N+n$ with $n\to\infty$ and is not treated here.
\end{remark}

\section{How many derivatives can be matched, and the optimal error}\label{sec:opt}
In this section $b$ is given by \eqref{target}, $|I|=s$. We use the comparison lemma with $J=I$, so that $\n v$ measures the part of $h$ that is not explained by the main frequencies. Let
\[
P(X)=X^2Q(X)^2,\qquad\Gamma=\cL(P)=2\sum_iq_i^2X_i^2P''(X_i)=4\sum_iq_i^2X_i^4Q'(X_i)^2>0 .
\]

\begin{lemma}\label{meas}
Let $m\ge2s+1$, and let $V$ be matched with $|b_p(V)-b|=O(e)$ in $\R^m$. Put
\[
\lambda_p=\frac4{e^2}\sum_{l>0,\,l\notin N+I}|v_l|^2\,\delta_{X_{l-N}} .
\]
Then $\lambda_p(\mathcal S_I)=O(1)$, and for every $T$ with $\deg T<m$ and $Q\mid T$
\begin{equation}\label{meas2}
p\,T\cdot(b_p(V)-b)=\cL(T)+\int T\,d\lambda_p+o(1).
\end{equation}
\end{lemma}
\begin{proof}
We use Lemma~\ref{comp} and Proposition~\ref{first}. With $T=Q^2$, which is bounded below on $\mathcal S_I$, \eqref{ident} gives $\varsigma^2=O(e)$, which is the bound on the mass. For general $T$ the error in \eqref{ident} is then $O(e^{3/2})$, and $(T_e-T)\cdot(b_p-b)=O(e^2)$. Now divide by $e$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{count}(i)]
It is enough to consider $m=2s+3$. If $|b_p(V)-b|=o(e)$ along a sequence, then \eqref{meas2} with $T=P$ gives $0\ge\Gamma$ in the limit, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{count}(ii)]
Let $m=2s+2$. Choose indices such that their nodes satisfy
\[
Y_1<Y_2<\dots<Y_{2s+1}<0<Y_{2s+2},\qquad-\sum_{k\ne j}Y_k^{-1}>D\quad(1\le j\le m).
\]
This is possible: fix the positive node, and take the negative $Y_k^{-1}=d_{n}$ sufficiently large in modulus. Let the elements of $I$ correspond to $Y_2,Y_4,\dots,Y_{2s}$. Let $\Pi_j$ be the interpolation polynomials of degree $m-1$ with $\Pi_j(Y_k)=\delta_{jk}$. If $Y_j$ is not one of the main nodes, then $Q\mid\Pi_j$, and by \eqref{L}, as $q\to0$,
\[
-\cL(\Pi_j)\longrightarrow-2D^2\Pi_j(0)+2D\,\Pi_j'(0)=2D\,\Pi_j(0)\Big(-\sum_{k\ne j}Y_k^{-1}-D\Big).
\]
The sign of $\Pi_j(0)$ is $(-1)^{j+1}$ for $j\le2s+1$, and it is positive for $j=2s+2$. So the $s+2$ limits that belong to the nodes $Y_1,Y_3,\dots,Y_{2s+1},Y_{2s+2}$ are positive, and for small $q$ the numbers $\lambda_j=-\cL(\Pi_j)$ are positive as well. The polynomials $\Pi_j$ for these $j$ form a basis of $\cN_I$, and therefore $-\cL=\sum_j\lambda_jE_{Y_j}$ on $\cN_I$. As $\dim\cN_I=s+2$, this is an interior point of $\cC_I$. By Proposition~\ref{first}, $\varrho=-\cL$ and $L=1$. The assertion follows from Proposition~\ref{step}(ii), since $J=I$ is admissible with $T_0=Q^2$.
\end{proof}

\subsection{Proof of Theorem~\ref{opt}}
Let $m=2s+2$. The polynomials $T$ of degree less than $m$ with $Q\mid T$ form the space $\cN_I$ of dimension $s+2$, and $\cC_I$ is a closed cone by (A1) with $T_0=Q^2$. Let $\varrho=-\cL|_{\cN_I}$.

\emph{The lower bound.} Consider exact solutions of $b_p(V)=b$ in $\R^m$. By \eqref{mass} and Lemma~\ref{unif} the coordinate $b_{p,m}$ is bounded. We apply Lemma~\ref{comp} in $\R^{m+1}$, that is, with polynomials of degree at most $m$, and with $b$ extended by $b_m$. For $T=Q^2$ the first term in \eqref{ident} vanishes, since $T_e$ has degree less than $m$. So $\varsigma^2=O(e)$, where at this point we only know $\delta=|b_{p,m}-b_m|=O(1)$. Next we take $T=P$. Since $P$ is monic of degree $m$, the first term in \eqref{ident} is $b_{p,m}-b_m$. All other terms are $O(e)$, because $R_I=O(e)$ and $\varsigma^2=O(e)$. Hence $\delta=O(e)$, and Lemma~\ref{meas} applies in $\R^{m+1}$. For $\deg T\le m$ and $Q\mid T$ it gives
\begin{equation}\label{E}
[X^m]T\cdot E_p=\cL(T)+\int T\,d\lambda_p+o(1),\qquad E_p:=p(b_{p,m}(V)-b_m).
\end{equation}
Here we used that $T_e-T$ has degree less than $s$, so that $T_e\cdot(b_p-b)=[X^m]T\cdot(b_{p,m}-b_m)$. For $T\in\cD$ this shows $\liminf E_p\ge\cL(T)$. In particular $\sup_\cD\cL$ is finite, and since $P\in\cD$, it is at least $\Gamma$. For $T\in\cN_I$ we get $\varrho(T)=\int T\,d\lambda_p+o(1)$, hence $\varrho\in\cC_I$, and $T=P$ gives $E_p=\Gamma+\int P\,d\lambda_p+o(1)$.

\emph{Duality.} We claim that
\begin{equation}\label{dual}
\Gamma+\min\Big\{\int P\,d\lambda:\lambda\ge0\text{ on }\mathcal S_I,\ \int T\,d\lambda=\varrho(T)\ (T\in\cN_I)\Big\}=\max_{T\in\cD}\cL(T).
\end{equation}
The minimum exists, because $\varrho\in\cC_I$ and $\int Q^2d\lambda=\varrho(Q^2)$ bounds the mass. Each $T\in\cD$ can be written as $T=P-H$ with $H\in\cN_I$, and for admissible $\lambda$
\[
\Gamma+\int P\,d\lambda-\cL(T)=\Gamma+\int P\,d\lambda-\Gamma-\varrho(H)=\int T\,d\lambda\ge0 ,
\]
so ``$\ge$'' holds, with equality if $T$ vanishes on the support of $\lambda$. Suppose first that $\varrho$ is an interior point of $\cC_I$. For $\varrho'\in\cC_I$ let $\gamma(\varrho')$ be the minimum of $\int P\,d\lambda$ over the representing measures of $\varrho'$. This is a convex function, homogeneous of degree one. It has a subgradient $H\in\cN_I$ at $\varrho$, that is, $\gamma(\varrho')\ge\gamma(\varrho)+(\varrho'-\varrho)(H)$. Homogeneity gives $\gamma(\varrho)=\varrho(H)$, and then $\varrho'=E_X$ gives $P(X)\ge\gamma(E_X)\ge H(X)$ on $\mathcal S_I$. So $T=P-H\in\cD$ and $\cL(T)=\Gamma+\varrho(H)=\Gamma+\gamma(\varrho)$. If $\varrho\in\partial\cC_I$ and $\varrho\ne0$, let $\lambda$ be its unique representing measure and $H$ as in the proof of Proposition~\ref{step}(iii). If $H$ has degree $a$ and leading coefficient $\eta$, then for large $C$ the polynomial
\[
T(X)=H(X)\big(C+X^{m-a}/\eta\big)
\]
is in $\cD$, since $\mathcal S$ is bounded, and it vanishes on $\supp\lambda$. Finally, if $\varrho=0$, then $\lambda=0$ and $T=P$ give equality in \eqref{dual} with the value $\Gamma$.

\emph{Attainment by exact solutions.} If $\varrho\in\partial\cC_I$ or $\varrho=0$, the representing measure of $\varrho$ is unique. By \eqref{E} every limit of the measures $\lambda_p$ represents $\varrho$, so $E_p\to M$ along every sequence of exact solutions. Now let $\varrho$ be an interior point. Let $\lambda_*$ be a minimizer in \eqref{dual}. By the equality case above, $\lambda_*$ is carried by the zeros of a maximizer $T$, so its support is finite. Let $\lambda_0$ be a representing measure of $\varrho$ with finite support in $\mathcal S_I\setminus\{0\}$ whose support contains $s+2$ points; it exists by the argument for Proposition~\ref{step}(ii). For $0<\kappa<1$ consider $(1-\kappa)\lambda_*+\kappa\lambda_0$. If $\lambda_*$ charges $0$, we move this mass to a node $X_n$, where $|n|$ is large depending on $\kappa$, and correct the resulting small error in the constraints by small changes of the masses of $\lambda_0$. So there are representing measures $\lambda^{(k)}=\sum_{j\in A_k}\lambda_j^{(k)}\delta_{X_j}$ with positive masses, finite support in $\mathcal S_I\setminus\{0\}$, spanning evaluations, and $\Gamma+\int P\,d\lambda^{(k)}\to M$. By the construction in the proof of Proposition~\ref{step}(ii), each of them yields regular exact solutions $V^{(k)}_N$ for $N\ge N_k$ with weights $w^*(e)+O(e)$ on $I$ and $e(\lambda^{(k)}_j+O(e))$ on $A_k$. Reading the expansion of $B_{I\cup A_k}$ in $\R^{m+1}$ and pairing with $P$ we get $E_p=\Gamma+\int P\,d\lambda^{(k)}+o(1)$ as $N\to\infty$. A diagonal choice gives $E_p\to M$.

\emph{The form of the maximizer.} The set of maximizers of $\cL$ on $\cD$ is convex and closed. Choose $m+1$ points of $\mathcal S_I\setminus\{0\}$. On $\cD$ the sum of the values at these points is a nonnegative function with bounded sublevel sets, by interpolation. So it attains its minimum on the set of maximizers, and the set of these minimizers is compact and convex. Let $T$ be one of its extreme points. Then $T$ is also an extreme point of $\cD$. Let $2h$ be the order of the zero of $T$ at $0$, which is even as before, and let $a_1,\dots,a_n$ be the distinct zeros of $T$ in $\mathcal S\setminus\{0\}$. Suppose that $2h+n<m$, and put $Y=X^{2h}\prod_j(X-a_j)$. Then $Q\mid Y$, $\deg Y<m$, and $|Y|\le CT$ on $\mathcal S$, because $T$ and $Y$ have the same order at $0$ and $T$ is positive on $\mathcal S$ except at the points $a_j$ and possibly $0$. So $T\pm\kappa Y\in\cD$ for small $\kappa>0$, which contradicts extremality. Hence $2h+n=m$, and $T=X^{2h}\prod_j(X-a_j)$ with simple zeros $a_j$. Since $T$ is monic of even degree and nonnegative on $\mathcal S$, it is positive to the left of its smallest zero, and between the first and the second zero it is negative, so that there are no points of $\mathcal S$ in this interval. In particular these two zeros are neighbours in $\mathcal S$ and lie on the same side of $0$. Continuing in this way we obtain \eqref{pairs}.\qed

\begin{example}
Let $\alpha=0$, $D=\frac12$, $I=\{2\}$ and $q=\frac1{100}$. The main node is $X_2=-\frac23$, and $X_1=-2$, $X_0=2$, $X_{-1}=\frac23$ are the nodes with the largest modulus among the others. The polynomial $T=(X^2-4)(X^2-\frac49)$ has the form \eqref{pairs}, and solving for the masses at $X_1,X_0,X_{-1}$ one finds that they are positive, so $\varrho$ is an interior point of $\cC_I$, $T$ is optimal and
\[
M=\cL(T)=\frac{3568}{3375}=1.0571\ldots,\qquad\Gamma=4q^2X_2^4=0.000079\ldots .
\]
So among potentials with $\nu(p)=p+\frac12$ whose derivatives $\nu',\dots,\nu^{(4)}$ have the prescribed values, the best error in $\nu^{(5)}$ is of order $p^{-2}$, with a constant that is much larger than the elementary bound $\Gamma$.
\end{example}

\section{A family on the boundary}\label{sec:ex}
\begin{proof}[Proof of Theorem~\ref{example}]
Here $I=\{4\}$ and $X_4=-\frac27$. Let $J=\{4,0,3\}$ and
\[
T(X)=\prod_{j\in J}(1-d_jX)=\big(1+\tfrac72X\big)\big(1-\tfrac12X\big)\big(1+\tfrac52X\big).
\]
The largest node is $X_0=2$, and $X_3=-\frac25$, $X_4=-\frac27$ are neighbours in $\mathcal S$. So $T\ge0$ on $\mathcal S$, with zeros exactly at $X_0,X_3,X_4$ and $T(0)=1$.

\emph{First step.} By Proposition~\ref{first} the functional $\varrho=-\cL$ on $\cN_I$ is explicit. The parameters have been chosen such that $\cL(T)=0$ for all $r$. So $\varrho$ is a combination of $E_{X_0}$ and $E_{X_3}$, and by interpolation its coefficients are
\begin{align*}
\lambda_0&=\frac{49(11r-14)(49r^3+76r^2+10r-28)}{96f^2},\\
\lambda_3&=\frac{6125(11r-14)(49r^3+208r^2-554r+476)}{24f^2}.
\end{align*}
Both are positive on $[2,10]$, as one sees by substituting $r=2+x$. Hence $\varrho\in\partial\cC_I$, and we are in case (iii) of Proposition~\ref{step} with $L=1$ and $J'=J$.

\emph{Second step.} Now $m-|J|=1$, the space $\cN_J$ is spanned by $T$, and $\cC_J$ is the half-line of functionals that are nonnegative at $T$. We write
\[
T\cdot R_J(e)=-\Delta_2(r)e^2-\Delta_3(r)e^3+O(e^4).
\]
The coefficients follow from the residue formulas of Section~\ref{sec:fam}, in which every step is a rational operation. The result is
\[
\Delta_2=-\frac{343(11r-14)\,G(r)}{16f^3},
\]
and $\Delta_3=\frac{49(11r-14)\,G_3(r)}{18432f^4}$ with
\begin{align*}
G_3={}&217028757386r^7-7476456660820r^6+1399015084103r^5+32966924812008r^4\\
&-7893180283670r^3-112758460753916r^2+172999869959880r-80641726113872 .
\end{align*}
By Sturm's theorem $G$ has exactly two zeros in $[2,10]$, both simple, and $G>0$ outside $[r_-,r_+]$ and $G<0$ inside. If $\Delta_2<0$, then $T\cdot R_2>0$, and Proposition~\ref{step}(ii) gives regular exact solutions. If $\Delta_2>0$, that is, for $r\in(r_-,r_+)$, part (i) gives the lower bound $ce^2$. This power is attained by the comparison potentials with weights $w^*(e)$.

\emph{Third step.} At $r=r_\pm$ we have $\Delta_2=0$. Rational isolating intervals show that $G_3(r_\pm)<0$; numerically $\Delta_3(r_-)=-329.4\ldots$ and $\Delta_3(r_+)=-1887.0\ldots$. So the leading coefficient of $R_J$ has order $L=3$ with $T\cdot R_3>0$, and again Proposition~\ref{step}(ii) gives regular exact solutions.
\end{proof}

The computation of $\lambda_0,\lambda_3,\Delta_2,\Delta_3$ and the sign checks were done in exact arithmetic over $\Q(r)$ by the program \texttt{anc/boundary\_certificate.py}.

The example also illustrates the difference between the cone condition and solvability: for all $r\in[2,10]$ the first correction $\varrho$ belongs to the closed cone $\cC_I$, but $b$ is attained only outside $(r_-,r_+)$.

\section*{Declarations}
This paper is part of AVEN, a research project initiated and directed by the author. The mathematics, the text and the programs were produced primarily by large language models. OpenAI ChatGPT produced a series of manuscripts in Chinese that contain Theorem~\ref{count}, the formula for $\cL$ and the duality in Theorem~\ref{opt}, the comparison with finite-gap potentials, Theorem~\ref{dich} for $m=4$ and one node, and the example of Theorem~\ref{example}. Anthropic Claude checked these manuscripts, reorganized the proofs so that everything is derived from the comparison lemma, found the proof of Proposition~\ref{first} given here, extended Theorem~\ref{dich} to all boundary points without mass at $0$ for $m\le4$ and to potentials without sign condition, replaced the treatment of the critical parameters $r_\pm$ by the third step above, and wrote this text. Two separate instances of Claude, which had not taken part in the writing, were then used as adversarial checkers. They found one gap in the proof of Theorem~\ref{opt}, which has been closed, and one of them recomputed $\lambda_0,\lambda_3,\Delta_2,\Delta_3$ at five values of $r$ by a different method. This is not peer review. No human has checked the proofs, no specialist has reviewed them, and there is no formal verification. A reader who wants to test the paper should begin with Lemmas~\ref{cover}, \ref{unif}, \ref{range} and~\ref{comp}.

Theorem~\ref{example} depends on the exact computation in \texttt{anc/boundary\_certificate.py}. The program \texttt{anc/numerical\_checks.py} compares the formulas of the paper with direct numerical solutions; it is not part of any proof. The author received no funding for this work and has no competing interests.

\end{document}